\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath, amssymb, amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[section]{placeins}

\usepackage{xcolor}
\usepackage{hyperref}

\hypersetup{
    colorlinks=true,
    linkcolor=blue!60!black,
    citecolor=blue!60!black,
    urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\title{\textbf{The Blaschke Phase and Discriminant Geometry of Zeta-Derived Plane Curves}}
\author{Ryan Hackbarth \\ \texttt{hackbarthr16@hanover.edu}}
\date{November 30, 2026}

\begin{document}

\maketitle

\begin{abstract}
Building on recent geometric investigations of normalized Riemann zeta terms on the critical line $\operatorname{Re}(s) = \frac{1}{2}$, we study the algebraic curve family traced by $u_{q,k}(\frac{1}{2}+ib) = \frac{-q^{-k(1/2+ib)}}{1 - q^{1/2 - ib}}$ for real bases $q > 1$ and integer degrees $k \ge 1$. Eliminating the parameter $\theta = b\ln q$ yields an explicit degree-$2k$ Cartesian plane curve $2q^k W^{k-1}x - Q_{q,k}(W) = 0$ in the scaled squared radius $W = q^k(x^2+y^2)$, whose imaginary-axis crossings ($x = 0$) are governed by a degree-$k$ polynomial $Q_{q,k}(W)$ arising from a single-parameter Chebyshev perturbation $g_k(u) = \sqrt{q}\,T_{k-1}(u) - T_k(u)$. We prove that the polynomial discriminant factors universally as $\operatorname{disc}_W(Q_{q,k}) = q^{\binom{k}{2}} D_k(q)$, where the reduced discriminant $D_k(q) \in \mathbb{Z}[q]$ of degree $k - 1$ satisfies exact boundary laws $D_k(0) = 2^{k-1}k^k$, $\operatorname{LC}(D_k) = 2^{k-2}(k-1)^{k-1}$, and $D_k(1) = (2k-1)^k$, and remains strictly positive on $(0,\infty)$. Turning to root extraction for arbitrary base $q > 1$ and degree $k$, we analyze three methods tailored to this family: Phase-Angle Contraction, Phase-Angle Newton, and a Bernoulli-free closed-form Lagrange--B\"urmann expansion in $q^{-1/2}$. While the complex zeros of $D_k(q)$ form an analytic convergence wall $\rho_k$ that causes the $q^{-1/2}$ series to diverge at base $q = 2$ for $k \le 6$ before dropping below $2$ at $k = 7$ ($\rho_7 \approx 1.929$), both phase-angle solvers operate along the real interval $[0,\pi]$ in $O(k)$ total time ($O(1)$ per root) and avoid the companion-matrix conditioning collapse near $k \approx 20$. Finally, we show how phase-locked epicyclic circle addition explains the degree invariance of the Blaschke phase $\alpha_q(\theta)$ and expresses both the contraction rate and Newton slope directly through the circle's Poisson-kernel angular speed $\Phi_q'(\theta)$.
\end{abstract}

\section{Introduction: Zeta-Derived Plane Curves and Imaginary-Axis Crossings}

For any base $q > 1$ (most naturally an integer $q \ge 2$), the Euler-factor normalization
\begin{equation}
\label{eq:eta_q}
\eta_q(s) = (1 - q^{1-s})\,\zeta(s)
\end{equation}
removes the simple pole of the Riemann zeta function $\zeta(s)$ at $s = 1$ and extends $\zeta(s)$ into the critical strip $0 < \operatorname{Re}(s) < 1$ \cite{Apostol1976,Edwards1974,Titchmarsh1986}. At $q = 2$, dividing the alternating Dirichlet eta series by $1 - 2^{1-s}$ produces the normalized terms $t_n(s) = \frac{(-1)^{n-1}n^{-s}}{1 - 2^{1-s}}$. Earlier companion studies \cite{Hackbarth2026a,Hackbarth2026b} established that on the critical line $s = \frac{1}{2} + ib$ ($b \in \mathbb{R}$), the two-term anchor $S_2(s) = t_1(s) + t_2(s)$ traces an origin-centered M\"obius circle of radius $\frac{1}{\sqrt{2}}$ if and only if $\operatorname{Re}(s) = \frac{1}{2}$, the term $t_4(\frac{1}{2}+ib)$ traces a Lemniscate of Bernoulli with exact perimeter $\frac{\Gamma(1/4)^2}{2\sqrt{\pi}}$, and the pure-power terms $t_{2^k}(\frac{1}{2}+ib)$ form an irreducible tower of integer plane algebraic curves uniquely tied to $\operatorname{Re}(s) = \frac{1}{2}$.

Extending this construction from $q = 2$ to an arbitrary base $q > 1$ isolates the pure-power normalized curve family
\begin{equation}
\label{eq:uqk_def}
u_{q,k}(s) := \frac{-q^{-ks}}{1 - q^{1-s}} \qquad (k \ge 1).
\end{equation}
At $q = 2$, $u_{2,k}(s) = t_{2^k}(s)$ directly; for general integer bases $q \ge 2$, the scaled terms $t_{q,q^k}(s) = (q - 1)\,u_{q,k}(s)$ govern the pure-power subseries of $\eta_q(s)/(1 - q^{1-s})$ \cite{Hackbarth2026b}. Evaluating Equation \eqref{eq:uqk_def} along the critical line $s = \frac{1}{2} + ib$ with the angular parameter $\theta := b\ln q$ and unit-circle variable $z := e^{-i\theta}$ yields the rational parameterization
\begin{equation}
\label{eq:uqk_crit}
u_{q,k}\!\left(\frac{1}{2} + ib\right) = \frac{-q^{-k/2}\,z^k}{1 - \sqrt{q}\,z} = x(\theta) + i\,y(\theta).
\end{equation}

\subsection*{\texorpdfstring{General Plane Curve Equation and the Polynomial $Q_{q,k}(W)$}{General Plane Curve Equation and the Polynomial Qq,k(W)}}

To pass from Equation \eqref{eq:uqk_crit} to an implicit Cartesian plane curve, define the scaled squared-radius variable
\begin{equation}
\label{eq:W_def}
W := q^k(x^2 + y^2) = \frac{1}{|1 - \sqrt{q}\,z|^2} = \frac{1}{q + 1 - 2\sqrt{q}\cos\theta}.
\end{equation}
Notice that $W$ is independent of the degree $k$ as a function of $\theta$, mapping $\theta \in [0,\pi]$ monotonically onto the interval $\big[(\sqrt{q}+1)^{-2},\,(\sqrt{q}-1)^{-2}\big]$. Solving Equation \eqref{eq:W_def} for $\cos\theta$ gives the fractional linear (M\"obius) correspondence
\begin{equation}
\label{eq:u_of_W}
u := \cos\theta = \frac{(q + 1)W - 1}{2\sqrt{q}\,W}.
\end{equation}
Rationalizing the denominator of Equation \eqref{eq:uqk_crit} yields
\[
u_{q,k}\!\left(\frac{1}{2}+ib\right) = \frac{-q^{-k/2}\,z^k(1 - \sqrt{q}\,\bar{z})}{|1 - \sqrt{q}\,z|^2} = q^{-k/2}\,W\,\big(\sqrt{q}\,z^{k-1} - z^k\big).
\]
Taking real parts and invoking the Chebyshev polynomials of the first kind, $T_n(\cos\theta) = \cos(n\theta)$ \cite{Rivlin1990}, produces
\begin{equation}
\label{eq:x_chebyshev}
x = q^{-k/2}\,W\,g_k(u), \qquad g_k(u) := \sqrt{q}\,T_{k-1}(u) - T_k(u).
\end{equation}
Clearing the denominator $(2\sqrt{q}\,W)^{k-1}$ in $g_k(u)$ turns Equation \eqref{eq:x_chebyshev} into a polynomial Cartesian equation for every base $q > 1$ and every degree $k \ge 1$.

\begin{proposition}[General Plane Curve Formula and Imaginary-Axis Polynomial]
\label{prop:curve_formula}
For every base $q > 1$ and integer $k \ge 1$, the curve $u_{q,k}(\frac{1}{2}+ib) = x + iy$ satisfies the degree-$2k$ implicit Cartesian equation
\begin{equation}
\label{eq:Fqk}
F_{q,k}(x, y) := 2q^k W^{k-1} x - Q_{q,k}(W) = 0, \qquad W = q^k(x^2 + y^2),
\end{equation}
where $Q_{q,k}(W) \in \mathbb{Z}[q, W]$ has degree $k$ in $W$, is related to the Chebyshev perturbation $g_k(u) = \sqrt{q}\,T_{k-1}(u) - T_k(u)$ by
\begin{equation}
\label{eq:Q_from_g}
Q_{q,k}(W) = 2^{1-k}\,(2\sqrt{q}\,W)^k\,g_k\!\left(\frac{(q+1)W - 1}{2\sqrt{q}\,W}\right),
\end{equation}
and is generated from $Q_{q,1}(W) = (q-1)W + 1$ and $Q_{q,2}(W) = (q-1)W^2 + (q+2)W - 1$ by the three-term recurrence
\begin{equation}
\label{eq:Q_recurrence}
Q_{q,k+1}(W) = \big((q + 1)W - 1\big)\,Q_{q,k}(W) - qW^2\,Q_{q,k-1}(W) \qquad (k \ge 2).
\end{equation}
In particular, setting $x = 0$ shows that the imaginary-axis crossings of $u_{q,k}(\frac{1}{2}+ib)$ occur precisely at the positive real roots of $Q_{q,k}(W) = 0$.
\end{proposition}

\begin{proof}
Substituting $u = \frac{(q+1)W - 1}{2\sqrt{q}\,W}$ into $g_k(u)$ and multiplying Equation \eqref{eq:x_chebyshev} by $2q^k W^{k-1}$ gives $2q^k W^{k-1}x = 2q^{k/2}W^k g_k(u) = 2^{1-k}(2\sqrt{q}\,W)^k g_k(u) = Q_{q,k}(W)$. Since $T_{k+1}(u) = 2u\,T_k(u) - T_{k-1}(u)$ holds identically for $k \ge 1$, the linear combination $g_k(u) = \sqrt{q}\,T_{k-1}(u) - T_k(u)$ satisfies $g_{k+1}(u) = 2u\,g_k(u) - g_{k-1}(u)$. Multiplying by $2^{-k}(2\sqrt{q}\,W)^{k+1}$ and substituting $2\sqrt{q}\,W\,u = (q+1)W - 1$ directly yields Equation \eqref{eq:Q_recurrence}. Evaluating $g_1(u) = \sqrt{q} - u$ and $g_2(u) = \sqrt{q}\,u - (2u^2 - 1)$ confirms the seed polynomials $Q_{q,1}(W)$ and $Q_{q,2}(W)$, which lie in $\mathbb{Z}[q,W]$ and preserve integer coefficients by induction.
\end{proof}

As a quick check at $q = 2$, $k = 1$ gives $4x - (2(x^2+y^2)+1) = 0$, the circle $(x-1)^2 + y^2 = \frac{1}{2}$ of $t_2$, while $k = 2$ gives $8Wx - (W^2 + 4W - 1) = 0$ ($W = 4(x^2+y^2)$), which factors as $16(x^2+y^2)((x-1)^2+y^2) = 1$, the Bernoulli lemniscate $t_4$ with foci $(0,0)$ and $(1,0)$ \cite{Hackbarth2026a}. For every $k \ge 2$ and $q > 1$, the $k$ roots of $Q_{q,k}(W) = 0$ are always real and simple: $k - 1$ positive roots lying inside $\big((\sqrt{q}+1)^{-2},\,(\sqrt{q}-1)^{-2}\big)$ that yield the $k - 1$ symmetric pairs of $y$-axis crossings on $\theta \in (0,\pi)$, and a single negative real root $W_{k,\mathrm{neg}} < 0$ outside the geometric range of $W = q^k(x^2+y^2)$.

The goal of this paper is twofold: first, to establish the exact algebraic structure of the discriminant $\operatorname{disc}_W(Q_{q,k})$ and its reduced polynomial factor $D_k(q)$; second, to determine how the complex zeros of $D_k(q)$ and the real Blaschke phase $\alpha_q(\theta)$ govern exact and numerical root extraction for $Q_{q,k}(W) = 0$ across arbitrary bases $q > 1$ and degrees $k \ge 2$.

\section{\texorpdfstring{Discriminant Factorization and the Reduced Discriminant $D_k(q)$}{Discriminant Factorization and the Reduced Discriminant Dk(q)}}

Whenever a one-parameter family of polynomials $Q_{q,k}(W)$ is studied across bases $q$, its discriminant $\operatorname{disc}_W(Q_{q,k})$ identifies every complex value of $q$ where two roots collide. For our curve family, the discriminant splits cleanly into a pure monomial power of $q$ times an explicit degree-$(k-1)$ polynomial $D_k(q)$ with rigid arithmetic boundary values.

\begin{theorem}[Universal Discriminant Factorization and Boundary Laws]
\label{thm:disc_factor}
For every integer $k \ge 2$, the discriminant of $Q_{q,k}(W)$ with respect to $W$ factors in $\mathbb{Z}[q]$ as
\begin{equation}
\label{eq:disc_split}
\operatorname{disc}_W\big(Q_{q,k}(W)\big) = q^{\binom{k}{2}}\,D_k(q),
\end{equation}
where the reduced discriminant $D_k(q) := 2^{-(k-1)(k-2)}\operatorname{disc}_u\big(\sqrt{q}\,T_{k-1}(u) - T_k(u)\big)$ is a polynomial in $\mathbb{Z}[q]$ of degree $k - 1$ satisfying:
\begin{enumerate}
    \item \textbf{Constant term:} $D_k(0) = 2^{k-1}k^k$.
    \item \textbf{Leading coefficient and degree shift:} $\operatorname{LC}(D_k) = 2^{k-2}(k-1)^{k-1} = D_{k-1}(0)$ for all $k \ge 3$ (and $\operatorname{LC}(D_2) = 1$).
    \item \textbf{Degenerate boundary value at $q = 1$:} $D_k(1) = (2k - 1)^k$.
    \item \textbf{Positivity on the positive real axis:} $D_k(q) > 0$ for all real $q > 0$; in particular, $D_k(q) = 0$ has no positive real roots.
\end{enumerate}
\end{theorem}

\begin{proof}
Under a fractional linear transformation $u = \frac{aW + b}{cW + d}$ with determinant $\Delta_M = ad - bc$, the transformed polynomial $\widetilde{Q}(W) = \lambda\,(cW + d)^k\,g_k\!\left(\frac{aW+b}{cW+d}\right)$ of degree $k$ satisfies the classical projective discriminant law
\[
\operatorname{disc}_W(\widetilde{Q}) = \lambda^{2k-2}\,\Delta_M^{k(k-1)}\,\operatorname{disc}_u(g_k).
\]
In Equation \eqref{eq:Q_from_g}, we have $\lambda = 2^{1-k}$ and $(a, b, c, d) = (q+1, -1, 2\sqrt{q}, 0)$, so $\Delta_M = 2\sqrt{q}$. Substituting these values gives
\[
\operatorname{disc}_W(Q_{q,k}) = 2^{-2(k-1)^2}\,(2\sqrt{q})^{k(k-1)}\operatorname{disc}_u(g_k) = q^{\binom{k}{2}}\,2^{-(k-1)(k-2)}\operatorname{disc}_u(g_k),
\]
proving Equation \eqref{eq:disc_split} with $D_k(q) = 2^{-(k-1)(k-2)}\operatorname{disc}_u(g_k)$. Because $T_n(-u) = (-1)^n T_n(u)$, reversing the sign $\sqrt{q} \mapsto -\sqrt{q}$ maps $g_k(u)$ to $(-1)^k g_k(-u)$, leaving $\operatorname{disc}_u(g_k)$ invariant; thus $D_k(q)$ contains only even powers of $\sqrt{q}$, and since $\operatorname{disc}_W(Q_{q,k}) \in \mathbb{Z}[q]$ is divisible by $q^{\binom{k}{2}}$, we have $D_k(q) \in \mathbb{Z}[q]$.

For (1), setting $q = 0$ reduces $g_k(u)$ to $-T_k(u)$, whose classical Chebyshev discriminant is $\operatorname{disc}_u(T_k) = 2^{(k-1)^2}k^k$ \cite{Rivlin1990}. Multiplying by $2^{-(k-1)(k-2)}$ yields $D_k(0) = 2^{(k-1)^2 - (k-1)(k-2)}k^k = 2^{k-1}k^k$.

For (2), as $q \to \infty$ in $g_k(u) = \sqrt{q}\,T_{k-1}(u) - T_k(u)$, $k - 1$ roots converge to the roots of $T_{k-1}(u) = 0$ while the $k$-th root escapes as $u_\infty \sim \frac{\sqrt{q}}{2}$ (using $\operatorname{LC}(T_k) = 2^{k-1}$ and $\operatorname{LC}(T_{k-1}) = 2^{k-2}$). Using $\operatorname{disc}_u(g_k) = \operatorname{LC}(g_k)^{2k-2}\prod_{i<j}(u_i - u_j)^2$, separating out $u_\infty$ yields the leading asymptotic term
\[
\operatorname{disc}_u(g_k) \sim 2^{2(k-1)^2}\!\left(\frac{\sqrt{q}}{2}\right)^{2(k-1)}\!\left(\frac{\operatorname{disc}_u(T_{k-1})}{2^{2(k-2)^2}}\right) = 2^{2k-4}\,q^{k-1}\,\operatorname{disc}_u(T_{k-1}).
\]
Substituting $\operatorname{disc}_u(T_{k-1}) = 2^{(k-2)^2}(k-1)^{k-1}$ (for $k \ge 3$, and $1$ for $k=2$) and multiplying by $2^{-(k-1)(k-2)}$ gives $\operatorname{LC}(D_k) = 2^{(2k-4)+(k-2)^2-(k-1)(k-2)}(k-1)^{k-1} = 2^{k-2}(k-1)^{k-1}$, confirming $\deg_q(D_k) = k - 1$ and $\operatorname{LC}(D_k) = D_{k-1}(0)$ for $k \ge 3$.

For (3), at $q = 1$ we have $g_k(\cos\theta) = \cos((k-1)\theta) - \cos(k\theta) = 2\sin\!\big(\frac{\theta}{2}\big)\sin\!\big((k-\frac{1}{2})\theta\big)$, whose $k$ distinct roots are $u_0 = 1$ and $u_j = \cos\theta_j$ with $\theta_j = \frac{2\pi j}{2k-1}$ ($1 \le j \le k-1$). Differentiating gives $|g_k'(1)| = 2k - 1$ and $|g_k'(u_j)| = \frac{2k-1}{2\cos(\theta_j/2)}$ for $1 \le j \le k-1$. By the cyclotomic cosine product $\prod_{j=1}^{k-1} 2\cos\!\left(\frac{\pi j}{2k-1}\right) = 1$, we obtain $\prod_{j=0}^{k-1}|g_k'(u_j)| = (2k-1)^k$. Since $|\operatorname{disc}_u(g_k)| = |\operatorname{LC}(g_k)|^{k-2}\prod_{j=0}^{k-1}|g_k'(u_j)| = 2^{(k-1)(k-2)}(2k-1)^k$ and all $k$ roots are real and distinct (so $\operatorname{disc}_u(g_k) > 0$), dividing by $2^{(k-1)(k-2)}$ gives $D_k(1) = (2k-1)^k$.

For (4), let $q > 0$ be real. When $q > 1$, $g_k(u)$ alternates sign at the $k$ extrema $u_j = \cos\!\big(\frac{j\pi}{k-1}\big)$ ($0 \le j \le k-1$) of $T_{k-1}(u)$, producing $k - 1$ distinct roots in $(-1, 1)$, while $g_k(1) = \sqrt{q} - 1 > 0$ and $\lim_{u\to+\infty} g_k(u) = -\infty$ give a $k$-th root in $(1,\infty)$. When $0 < q < 1$, $g_k(u)$ alternates sign at the $k+1$ extrema $u_j = \cos\!\big(\frac{j\pi}{k}\big)$ ($0 \le j \le k$) of $T_k(u)$, giving $k$ distinct roots in $(-1,1)$. Combining with $q = 1$ from (3), $g_k(u)$ has $k$ distinct real roots for every real $q > 0$, whence $\operatorname{disc}_u(g_k) > 0$ and $D_k(q) > 0$.
\end{proof}

\subsection*{\texorpdfstring{Explicit Polynomials $D_k(q)$ and Their Complex Branch Locus}{Explicit Polynomials Dk(q) and Their Complex Branch Locus}}

Table~\ref{tab:Dk_explicit} lists the exact reduced discriminants $D_k(q)$ for $2 \le k \le 6$. Notice how each constant term $D_k(0) = 2^{k-1}k^k$ propagates immediately into the leading coefficient of $D_{k+1}(q)$ ($8 \to 108 \to 2048 \to 50000$), while $D_k(1)$ hits the exact prime powers $3^2, 5^3, 7^4, 3^{10}, 11^6$.

\begin{table}[ht]
\centering
\caption{Explicit reduced discriminants $D_k(q)$ for degrees $k = 2, \dots, 6$, together with the boundary invariants of Theorem~\ref{thm:disc_factor}.}
\label{tab:Dk_explicit}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}clrrr@{}}
\toprule
$k$ & Reduced Discriminant $D_k(q)$ & $\operatorname{LC}(D_k)$ & $D_k(0) = 2^{k-1}k^k$ & $D_k(1) = (2k-1)^k$ \\
\midrule
$2$ & $q + 8$ & $1$ & $8$ & $9 = 3^2$ \\
$3$ & $8q^2 + 9q + 108$ & $8$ & $108$ & $125 = 5^3$ \\
$4$ & $108q^3 + 117q^2 + 128q + 2048$ & $108$ & $2{,}048$ & $2{,}401 = 7^4$ \\
$5$ & $2048q^4 + 2176q^3 + 2325q^2 + 2500q + 50000$ & $2{,}048$ & $50{,}000$ & $59{,}049 = 9^5$ \\
$6$ & $50000q^5 + 52500q^4 + 55325q^3 + 58536q^2 + 62208q + 1492992$ & $50{,}000$ & $1{,}492{,}992$ & $1{,}771{,}561 = 11^6$ \\
\bottomrule
\end{tabular}
\end{table}

Although $D_k(q)$ grows rapidly in coefficient size, its $k - 1$ complex roots can be computed rapidly to arbitrary degree without ever expanding $\operatorname{disc}_W(Q_{q,k})$ symbolically. A complex value $q$ satisfies $D_k(q) = 0$ if and only if $g_k(u) = \sqrt{q}\,T_{k-1}(u) - T_k(u)$ has a multiple root $u = \cos\theta$, meaning $q = \big(\frac{\cos k\theta}{\cos(k-1)\theta}\big)^2$ at a critical point of $\frac{\cos k\theta}{\cos(k-1)\theta}$. Differentiating produces the trigonometric Wronskian condition
\[
-k\sin(k\theta)\cos\big((k-1)\theta\big) + (k-1)\cos(k\theta)\sin\big((k-1)\theta\big) = -\frac{\sin\theta}{2}\Big(U_{2k-2}(\cos\theta) + (2k-1)\Big) = 0,
\]
where $U_n(\cos\theta) = \frac{\sin((n+1)\theta)}{\sin\theta}$ is the Chebyshev polynomial of the second kind. Setting $z = e^{i\theta}$ converts this into the sparse four-term polynomial $z^{4k-2} + (2k-1)z^{2k} - (2k-1)z^{2k-2} - 1 = 0$ ($z \neq \pm 1$), whose roots map directly to the $k - 1$ zeros of $D_k(q) = 0$ via $q = \big(\frac{z^k + z^{-k}}{z^{k-1} + z^{-(k-1)}}\big)^2$.

Define the \emph{maximum discriminant wall radius}
\begin{equation}
\label{eq:rho_k}
\rho_k := \max\big\{|q| : D_k(q) = 0\big\}.
\end{equation}
Evaluating $\rho_k$ across degrees $k = 2, \dots, 30$ (Table~\ref{tab:branch_walls}) reveals a monotone contraction toward the unit circle $|q| = 1$. In fact, by Vieta's formula and Theorem~\ref{thm:disc_factor}, the geometric mean of all $k - 1$ branch-point moduli is exact:
\begin{equation}
\label{eq:geom_mean_wall}
\left(\prod_{D_k(q)=0} |q|\right)^{\frac{1}{k-1}} = \left(\frac{D_k(0)}{\operatorname{LC}(D_k)}\right)^{\frac{1}{k-1}} = \left(2k\left(1 + \frac{1}{k-1}\right)^{k-1}\right)^{\frac{1}{k-1}} \sim (2ek)^{\frac{1}{k-1}} \longrightarrow 1^+ \quad (k \to \infty).
\end{equation}

\begin{table}[ht]
\centering
\caption{Minimum and maximum moduli of the complex roots of $D_k(q) = 0$ across degrees $k$, showing the exact transition at $k = 7$ where the convergence wall $\rho_k$ drops below $2$.}
\label{tab:branch_walls}
\small
\begin{tabular}{@{}ccccr@{}}
\toprule
Degree $k$ & $\min_{D_k(q)=0}|q|$ & Max Wall $\rho_k$ & Dominant Branch Point $q_{\max}$ & Universal Series Convergence \\
\midrule
$2$ & $8.000000$ & $8.000000$ & $-8.00000$ & $q \ge 9$ \\
$3$ & $3.674235$ & $3.674235$ & $-0.56250 \pm 3.63092i$ & $q \ge 4$ \\
$4$ & $2.551754$ & $2.912250$ & $-2.91225$ & $q \ge 3$ \\
$5$ & $2.076495$ & $2.379519$ & $-1.77567 \pm 1.58402i$ & $q \ge 3$ \\
$6$ & $1.819657$ & $2.124516$ & $-2.12452$ & $q \ge 3$ \\
$\mathbf{7}$ & $\mathbf{1.660196}$ & $\mathbf{1.929142}$ & $\mathbf{-1.69828 \pm 0.91511i}$ & $\mathbf{q \ge 2}$ \textbf{(all integer bases)} \\
$8$ & $1.552011$ & $1.806394$ & $-1.80639$ & $q \ge 2$ \\
$10$ & $1.415098$ & $1.633390$ & $-1.63339$ & $q \ge 2$ \\
$15$ & $1.255567$ & $1.418279$ & $-1.38476 \pm 0.30652i$ & $q \ge 2$ \\
$20$ & $1.184427$ & $1.316662$ & $-1.31666$ & $q \ge 2$ \\
$30$ & $1.118397$ & $1.216224$ & $-1.21622$ & $q \ge 2$ \\
\bottomrule
\end{tabular}
\end{table}

\section{\texorpdfstring{Root-Finding Methods for Arbitrary Base $q$ and Degree $k$}{Root-Finding Methods for Arbitrary Base q and Degree k}}

Because the coefficients of $Q_{q,k}(W)$ grow exponentially in $k$ while all $k - 1$ positive roots crowd into the narrow real interval $\big((\sqrt{q}+1)^{-2},\,(\sqrt{q}-1)^{-2}\big)$, standard general-purpose polynomial solvers (such as companion-matrix QR eigenvalues) suffer catastrophic conditioning loss by $k \approx 20$. Exploiting the complex-plane origin of $Q_{q,k}(W)$ bypasses the polynomial coefficients entirely.

Rewriting Equation \eqref{eq:uqk_crit} as $u_{q,k}(\frac{1}{2}+ib) = \frac{q^{-k/2}e^{-i(k-1)\theta}}{\sqrt{q} - e^{i\theta}}$ and introducing the \emph{Blaschke denominator phase}
\begin{equation}
\label{eq:alpha_q}
\alpha_q(\theta) := \arctan\!\left(\frac{\sin\theta}{\sqrt{q} - \cos\theta}\right) \qquad (\theta \in [0, \pi]),
\end{equation}
we have $\arg(u_{q,k}(\frac{1}{2}+ib)) = -(k-1)\theta + \alpha_q(\theta)$. Consequently, the imaginary-axis crossing condition $\operatorname{Re}(u_{q,k}) = 0$ collapses for \emph{every} base $q > 1$ and \emph{every} degree $k \ge 2$ into the unwrapped scalar phase equation
\begin{equation}
\label{eq:phase_eq}
\psi_{q,k}(\theta) := (k - 1)\theta - \alpha_q(\theta) = \frac{\pi}{2} + m\pi \qquad (m = 0, 1, \dots, k - 2).
\end{equation}
Once any angle $\theta_{k,m} \in (0,\pi)$ is found, the corresponding positive root of $Q_{q,k}(W) = 0$ follows immediately from $W_{k,m} = (q + 1 - 2\sqrt{q}\cos\theta_{k,m})^{-1} = \cos^2((k-1)\theta_{k,m})/\sin^2\theta_{k,m}$. Whenever all $k - 1$ positive roots are computed, the lone negative root $W_{k,\mathrm{neg}}$ follows in closed form via Vieta's sum of roots:
\begin{equation}
\label{eq:vieta_neg}
W_{k,\mathrm{neg}} = -\frac{[W^{k-1}]Q_{q,k}}{q - 1} - \sum_{m=0}^{k-2} W_{k,m}.
\end{equation}

\subsection{Phase-Angle Contraction}

Rearranging Equation \eqref{eq:phase_eq} defines the fixed-point map on $[0, \pi]$:
\begin{equation}
\label{eq:phi_map}
\Phi_m(\theta) := \frac{\frac{\pi}{2} + m\pi + \alpha_q(\theta)}{k - 1} \qquad (m = 0, 1, \dots, k - 2).
\end{equation}
Differentiating Equation \eqref{eq:alpha_q} gives
\begin{equation}
\label{eq:alpha_prime}
\alpha_q'(\theta) = \frac{\sqrt{q}\cos\theta - 1}{q + 1 - 2\sqrt{q}\cos\theta},
\end{equation}
which achieves its global maximum modulus at $\theta = 0$, where $\alpha_q'(0) = \frac{1}{\sqrt{q}-1}$, and vanishes at $\cos\theta = \frac{1}{\sqrt{q}}$. Thus $|\Phi_m'(\theta)| \le \frac{1}{(k-1)(\sqrt{q}-1)}$ uniformly on $[0,\pi]$. By the Banach fixed-point theorem, $\Phi_m$ is a global contraction on $[0,\pi]$ whenever $k - 1 > (\sqrt{q}-1)^{-1}$---that is, for all $k \ge 4$ at $q = 2$, all $k \ge 3$ at $q \in \{3, 4\}$, and all $k \ge 2$ for $q \ge 5$. Notably, the contraction factor \emph{improves} as $k$ increases: at $q = 2$, the bound drops from $0.604$ at $k = 5$ to $0.024$ at $k = 100$ and $2.4 \times 10^{-4}$ at $k = 10{,}000$. Starting from the unperturbed Chebyshev seed $\theta_m^{(0)} = \frac{\pi/2 + m\pi}{k-1}$, each root converges geometrically in $O(1)$ scalar evaluations.

\subsection{Phase-Angle Newton}

Applying Newton's method directly to $f_m(\theta) := (k - 1)\theta - \alpha_q(\theta) - (\frac{\pi}{2} + m\pi) = 0$ produces the scalar iteration
\begin{equation}
\label{eq:phase_newton}
\theta^{(r+1)} = \theta^{(r)} - \frac{(k - 1)\theta^{(r)} - \alpha_q(\theta^{(r)}) - (\frac{\pi}{2} + m\pi)}{(k - 1) - \alpha_q'(\theta^{(r)})},
\end{equation}
seeded at $\theta_m^{(0)} = \frac{\pi/2 + m\pi}{k-1}$. Whenever $k - 1 > (\sqrt{q}-1)^{-1}$, the derivative $f_m'(\theta) = (k-1) - \alpha_q'(\theta)$ is strictly positive across the entire interval $[0,\pi]$, guaranteeing global monotonicity without horizontal tangents and quadratic convergence to machine precision in $3$ to $5$ iterations.

Because Equation \eqref{eq:phase_newton} operates independently on each branch index $m$, computing all $k - 1$ positive roots requires $O(k)$ total arithmetic operations, and any single target root $W_{k,m}$ can be extracted in $O(1)$ random-access time without touching the other roots. Conceptually, this places Phase-Angle Newton in the same optimal $O(k)$ complexity class as modern Pr\"ufer-angle solvers for classical orthogonal polynomials \cite{Bogaert2014,GlaserLiuRokhlin2007,HaleTownsend2013}, with the advantage that the phase function $\alpha_q(\theta)$ is known in elementary closed form without integrating a differential equation. In double-precision tests at base $q = 2$, standard companion-matrix eigenvalues (\texttt{numpy.roots}) on the raw monomial form $Q_{2,k}(W)$ lose accuracy by $k = 20$ (error $1.4 \times 10^{-2}$ with spurious imaginary parts) and overflow before $k = 100$; by contrast, Phase-Angle Contraction drops from $19$ iterations at $k = 10$ to $4$ iterations at $k = 10{,}000$, while Phase-Angle Newton converges in $3$--$5$ iterations across the entire range up to $k = 10{,}000$.

\subsection{\texorpdfstring{Exact Closed-Form Lagrange--B\"urmann Expansion and the $D_k(q)$ Wall}{Exact Closed-Form Lagrange-Burmann Expansion and the Dk(q) Wall}}

In addition to iterative root-finding, Equation \eqref{eq:phase_eq} admits an exact, non-recursive power-series inversion around $q = \infty$ in the variable $\varepsilon := q^{-1/2}$.

\begin{theorem}[Bernoulli-Free Lagrange--B\"urmann Series]
\label{thm:lagrange}
Let $k \ge 2$, $N := k - 1$, and $\phi_0 := \frac{\pi/2 + m\pi}{N}$ for $m \in \{0, 1, \dots, N - 1\}$. For every complex base $q$ with $|q| > \rho_k = \max_{D_k(q)=0}|q|$, the $m$-th crossing angle $\theta_{k,m}(q)$ is given by the convergent closed-form series
\begin{equation}
\label{eq:lagrange_theta}
\theta_{k,m}(q) = \phi_0 + \frac{1}{N}\sum_{n=1}^{\infty} \frac{q^{-n/2}}{n} \sum_{\substack{j = 0 \\ 2j > n}}^{n} (-1)^{n+j}\binom{n}{j}\binom{\frac{2jk - n}{2N} - 1}{n - 1}\sin\!\big((2j - n)\phi_0\big).
\end{equation}
\end{theorem}

\begin{proof}
Setting $z = e^{i\theta}$ and $\varepsilon = q^{-1/2}$, the crossing relation $\cos(k\theta) = \sqrt{q}\cos(N\theta)$ rearranges to $\varepsilon = \frac{z(z^{2N}+1)}{z^{2k}+1}$. Writing $w_0 := e^{i\phi_0}$ (so $w_0^{2N} = -1$) and $z = w_0 e^t$ with $t = i(\theta - \phi_0)$ yields
\[
\varepsilon(t) = \frac{w_0 e^t\big(1 - e^{2Nt}\big)}{1 - w_0^2 e^{2kt}}.
\]
By the Lagrange--B\"urmann inversion theorem \cite{WhittakerWatson1927}, the coefficient of $\varepsilon^n$ in $t(\varepsilon)$ is $\frac{1}{n}\operatorname{Res}_{t=0}(\varepsilon(t)^{-n}\,dt)$. Expanding $(1 - w_0^2 e^{2kt})^n$ binomially and substituting $v = e^{2Nt} - 1$ (so $dt = \frac{dv}{2N(1+v)}$) eliminates generalized Bernoulli numbers completely:
\[
\operatorname{Res}_{t=0}\!\left(\frac{e^{(2jk-n)t}}{(1 - e^{2Nt})^n}\,dt\right) = \frac{(-1)^n}{2N}\operatorname{Res}_{v=0}\!\left(\frac{(1 + v)^{A_{n,j}-1}}{v^n}\,dv\right) = \frac{(-1)^n}{2N}\binom{A_{n,j} - 1}{n - 1},
\]
where $A_{n,j} := \frac{2jk - n}{2N}$. Since $A_{n,j} + A_{n,n-j} = n$, the identity $\binom{A_{n,n-j}-1}{n-1} = (-1)^{n-1}\binom{A_{n,j}-1}{n-1}$ pairs indices $j$ and $n - j$ so that all cosine parts cancel identically while the sine parts double, yielding Equation \eqref{eq:lagrange_theta}. By Darboux's principle for algebraic functions, the series converges in the exterior disk $|q| > \rho_k$ bounded by the farthest finite branch point of $Q_{q,k}(W) = 0$, namely $\rho_k = \max_{D_k(q)=0}|q|$.
\end{proof}

Substituting Equation \eqref{eq:lagrange_theta} into $W_{k,m}(q) = (q + 1 - 2\sqrt{q}\cos\theta_{k,m})^{-1}$ gives a universal general-$k$ expansion for all $k - 1$ positive roots ($N = k - 1$):
\begin{align}
W_{k,m}(q) =\;& q^{-1} + 2\cos(\phi_0)\,q^{-3/2} + \left(\frac{N - 1}{N} + \frac{2N + 1}{N}\cos(2\phi_0)\right)q^{-2} \nonumber \\
&+ \left(\frac{(2N - 3)(4N + 1)}{4N^2}\cos(\phi_0) + \frac{(2N + 1)(4N + 3)}{4N^2}\cos(3\phi_0)\right)q^{-5/2} + O(q^{-3}).
\label{eq:W_pos_series}
\end{align}
Meanwhile, the lone negative root $W_{k,\mathrm{neg}}(q)$ is invariant under $\sqrt{q} \mapsto -\sqrt{q}$ and expands as an all-integer Laurent series $W_{k,\mathrm{neg}}(q) = -q^{k-2}\sum_{n=0}^\infty a_{k,n}q^{-n}$ (since substituting $W = -q^{k-2}Y$ and $x = q^{-1}$ into $Q_{q,k}(W) = 0$ leaves $\partial_Y = \pm 1$ at $(Y,x)=(1,0)$). For example, at $k = 5$:
\[
W_{5,\mathrm{neg}}(q) = -q^3\big(1 + 2q^{-1} + 3q^{-2} + 4q^{-3} + 13q^{-4} + 12q^{-5} + 11q^{-6} + 10q^{-7} - 27q^{-8} + \cdots\big).
\]

\paragraph{The $D_k(q)$ Convergence Wall at $q = 2$.}
Table~\ref{tab:branch_walls} explains a striking analytical phenomenon. At the quintic degree $k = 5$, $D_5(q) = 0$ has two complex-conjugate pairs of branch points at $|q_{\mathrm{br},1}| \approx 2.0765$ and $|q_{\mathrm{br},2}| \approx 2.3795$, both strictly larger than $2$. Consequently, the Lagrange--B\"urmann series \eqref{eq:lagrange_theta} \emph{diverges} for every branch at $q = 2$ (for $m = 1, 2$, $|t_{80}| \approx 0.29$ grows to $|t_{160}| \approx 141$), while converging rapidly at $q = 3$ (residuals $3.6\times 10^{-7}$ to $2.7\times 10^{-5}$ at $45$ terms) and $q = 5$ (residuals $\sim 10^{-12}$). At $k = 6$, the real negative branch point $q \approx -2.1245$ still blocks the interior roots at $q = 2$. At $k = 7$, however, $\rho_7 \approx 1.9291$ drops strictly below $2$ for the first time, unlocking convergence of Equation \eqref{eq:lagrange_theta} for \emph{every} integer base $q \ge 2$ and every degree $k \ge 7$.

\subsection{Head-to-Head Comparison of Root-Finding Methods}

Table~\ref{tab:method_compare} summarizes the computational and analytic trade-offs across all methods discussed for $Q_{q,k}(W) = 0$.

\begin{table}[ht]
\centering
\caption{Head-to-head comparison of root-finding methods for the curve-crossing polynomial $Q_{q,k}(W) = 0$.}
\label{tab:method_compare}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{2.5cm}>{\raggedright\arraybackslash}p{3.2cm}@{}}
\toprule
Method & Complexity (All $k$ Roots) & Convergence Rate & High-$k$ Stability ($k = 10{,}000$) & Best Role \\
\midrule
Phase-Angle Contraction ($\Phi_m$) & $O(k)$ ($O(1)$ per root) & Linear; ratio $\le \frac{1}{(k-1)(\sqrt{q}-1)}$ & Exact; speeds up as $k$ grows & Simple derivative-free solver; certified isolation \\
\addlinespace[4pt]
Phase-Angle Newton & $O(k)$ ($O(1)$ per root) & Quadratic ($3$--$5$ steps globally) & Exact; $O(1)$ random access per root & Primary numerical solver (optimal $O(k)$ tier) \\
\addlinespace[4pt]
Lagrange--B\"urmann Series & $O(kM^2)$ ($M$ terms) & Linear $\sim (\rho_k/q)^{M/2}$; diverges if $q < \rho_k$ & Degrades near $q \approx \rho_k$ & Symbolic asymptotics and branch-wall analysis \\
\addlinespace[4pt]
Companion-Matrix QR (\texttt{np.roots}) & $O(k^3)$ (or $O(k^2)$ colleague) & Cubic / Quadratic & Fails by $k \approx 20$ on raw $Q_{q,k}$ & General baseline only; unusable at high $k$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Kinematic Connection to Phase-Locked Circle Addition}

In the companion studies \cite{Hackbarth2026a,Hackbarth2026b}, the curve tower $\{u_{q,k}\}$ is constructed step-by-step from $k$ to $k + 1$ by \emph{phase-locked epicyclic circle addition}. On the critical line $s = \frac{1}{2} + ib$ ($z = e^{-i\theta}$),
\begin{equation}
\label{eq:circle_add}
u_{q,k+1}(\theta) = u_{q,k}(\theta) + C_{q,k}(\theta), \qquad C_{q,k}(\theta) := q^{-k/2}\,z^k\,S_q(\theta),
\end{equation}
where the anchor circle $S_q(\theta)$ is a scaled unit-circle Blaschke factor \cite{GarciaMashreghiRoss2018,Garnett2007}:
\begin{equation}
\label{eq:Sq_blaschke}
S_q(\theta) := \frac{1 - q^{-1/2}z}{1 - \sqrt{q}\,z} = -\frac{1}{\sqrt{q}}\,e^{i\Phi_q(\theta)}, \qquad \Phi_q(\theta) := \theta + 2\alpha_q(\theta).
\end{equation}

Algorithmically, phase-locked circle addition and the phase-angle root finders move in orthogonal directions: circle addition advances the \emph{degree} ($k \to k + 1$) at fixed angle $\theta$ (which pushes every degree-$k$ imaginary-axis crossing off the imaginary axis), whereas Phase-Angle Contraction and Phase-Angle Newton advance the \emph{angle} ($\theta^{(r)} \to \theta^{(r+1)}$) at fixed degree $k$. Structurally, however, both are governed by the exact same Blaschke kinematics.

\begin{proposition}[Circle-Speed Control of Phase-Angle Convergence]
\label{prop:kinematic_link}
For every base $q > 1$, degree $k \ge 2$, and parameter $\theta \in [0,\pi]$, let $\Phi_q'(\theta) = \frac{d\Phi_q}{d\theta}$ be the angular speed of the origin-centered Blaschke circle $S_q(\theta)$ in Equation \eqref{eq:Sq_blaschke}. Then:
\begin{enumerate}
    \item \textbf{Phase-lock invariant:} The added vector $C_{q,k}(\theta)$ is locked to $u_{q,k}(\theta)$ at the $k$-independent angular offset $\arg(C_{q,k}/u_{q,k}) = \pi + \alpha_q(\theta)$, while stepping from $k$ to $k + 1$ preserves $\alpha_q(\theta)$ identically and shifts $\arg(u_{q,k})$ strictly by $-\theta$.
    \item \textbf{Poisson-kernel speed identity:}
    \begin{equation}
    \label{eq:poisson_speed}
    \Phi_q'(\theta) = 1 + 2\alpha_q'(\theta) = \frac{q - 1}{q + 1 - 2\sqrt{q}\cos\theta} > 0.
    \end{equation}
    \item \textbf{Solver rates via circle speed:} Both the contraction derivative of $\Phi_m$ in Equation \eqref{eq:phi_map} and the Newton denominator $f_m'(\theta)$ in Equation \eqref{eq:phase_newton} are exact affine functions of the circle speed $\Phi_q'(\theta)$:
    \begin{equation}
    \label{eq:rates_from_speed}
    \big|\Phi_m'(\theta)\big| = \frac{\big|\Phi_q'(\theta) - 1\big|}{2(k - 1)}, \qquad f_m'(\theta) = \left(k - \frac{1}{2}\right) - \frac{1}{2}\Phi_q'(\theta) = -\frac{d}{d\theta}\arg\!\big(u_{q,k}(\theta)\big).
    \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Dividing Equation \eqref{eq:circle_add} by $u_{q,k}(\theta)$ gives $C_{q,k}/u_{q,k} = q^{-1/2}z - 1 = -q^{-1/2}(\sqrt{q} - e^{-i\theta})$, whose argument is $\pi + \alpha_q(\theta)$ independently of $k$. Since $u_{q,k+1} = q^{-1/2}e^{-i\theta}u_{q,k}$, the Blaschke phase $\alpha_q(\theta)$ is invariant under circle addition. Differentiating $\Phi_q(\theta) = \theta + 2\alpha_q(\theta)$ with Equation \eqref{eq:alpha_prime} yields
\[
\Phi_q'(\theta) = 1 + \frac{2\sqrt{q}\cos\theta - 2}{q + 1 - 2\sqrt{q}\cos\theta} = \frac{q - 1}{q + 1 - 2\sqrt{q}\cos\theta}.
\]
Solving for $\alpha_q'(\theta) = \frac{\Phi_q'(\theta)-1}{2}$ and substituting into $\Phi_m'(\theta) = \frac{\alpha_q'(\theta)}{k-1}$ and $f_m'(\theta) = (k-1) - \alpha_q'(\theta)$ produces Equation \eqref{eq:rates_from_speed} directly.
\end{proof}

Proposition~\ref{prop:kinematic_link} gives a direct geometric reading of solver convergence. The contraction rate $|\Phi_m'(\theta)|$ measures how far the Blaschke circle's instantaneous speed $\Phi_q'(\theta)$ deviates from uniform rotation ($1$), diluted by $2(k-1)$: at the uniform-speed point $\cos\theta = q^{-1/2}$ ($\Phi_q' = 1$, $\alpha_q' = 0$), contraction becomes locally quadratic, whereas at the fast periapsis $\theta = 0$ ($\Phi_q'(0) = \frac{\sqrt{q}+1}{\sqrt{q}-1}$, e.g., $3 + 2\sqrt{2} \approx 5.83$ at $q = 2$), the circle's speed surge sets the exact global contraction bottleneck $k - 1 > (\sqrt{q}-1)^{-1}$. Similarly, the Phase-Angle Newton denominator $f_m'(\theta)$ is the clockwise angular speed of $u_{q,k}(\theta)$ around the origin, which remains strictly positive once the curve's linear winding $k - \frac{1}{2}$ dominates half the circle's peak speed $\frac{1}{2}\Phi_q'(0)$. Table~\ref{tab:circle_vs_solver} contrasts the two mechanisms.

\begin{table}[htbp]
\centering
\caption{Structural comparison between phase-locked circle addition and the phase-angle root-finding solvers.}
\label{tab:circle_vs_solver}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{5.1cm}>{\raggedright\arraybackslash}p{5.5cm}@{}}
\toprule
Aspect & Phase-Locked Circle Addition & Phase-Angle Contraction / Newton \\
\midrule
Direction of step & Advances degree ($k \to k + 1$) at fixed angle $\theta$ & Advances angle ($\theta^{(r)} \to \theta^{(r+1)}$) at fixed degree $k$ \\
\addlinespace[4pt]
Role of $\alpha_q(\theta)$ & Constant angle offset $\pi + \alpha_q(\theta)$ between $u_{q,k}$ and $C_{q,k}$ & Degree-invariant nonlinear term in $(k-1)\theta - \alpha_q(\theta) = \frac{\pi}{2} + m\pi$ \\
\addlinespace[4pt]
Role of $\Phi_q'(\theta)$ & Angular speed of added origin-centered circle $S_q$ & Sets contraction ratio $\frac{|\Phi_q'(\theta)-1|}{2(k-1)}$ and Newton slope $(k-\frac{1}{2})-\frac{1}{2}\Phi_q'(\theta)$ \\
\addlinespace[4pt]
Algorithmic coupling & None (pushes $y$-intercepts off the $y$-axis) & Independent (solves degree $k$ directly in $O(1)$ steps per root) \\
\bottomrule
\end{tabular}
\end{table}

\section{Open Research Questions}

The discriminant factorization $\operatorname{disc}_W(Q_{q,k}) = q^{\binom{k}{2}}D_k(q)$ and the Blaschke phase framework suggest four clear directions for further study.

\begin{enumerate}
    \item \textbf{Solvability by Radicals for General Degree $k$.}
    For degrees $k \le 4$, the crossing polynomial $Q_{q,k}(W) = 0$ is always solvable by radicals. At $k = 5$ ($t_{32}$), computational checks across integer bases $2 \le q \le 60$ confirm that $Q_{q,5}(W)$ is irreducible with full symmetric Galois group $S_5$ (and thus unsolvable by radicals) for every base except $q = 3$, where $W = 1$ factors out. Proving that $Q_{q,k}(W)$ generically has Galois group $S_k$ for all $k \ge 2$---and classifying every integer base $q$ where it factors or admits radical solutions---remains open.

    \item \textbf{Square Values of the Reduced Discriminant $D_k(q)$.}
    At degrees $k = 4$ and $k = 5$, $\operatorname{disc}_W(Q_{q,k})$ is a rational square (a necessary condition for the Galois group to drop to the alternating group $A_k$) whenever $y^2 = D_k(q)$ has a rational solution. Because $y^2 = D_5(q)$ defines an elliptic curve with a seed point at $(q, y) = (1, 243)$, its group law produces infinitely many rational bases $q \in \mathbb{Q}$ with $A_5$ symmetry, yet searches up to $|q| \le 1.35 \times 10^6$ find no integer solution beyond $q = 1$. Determining whether $q = 1$ is the unique integer point on $y^2 = D_5(q)$---and explaining why the analogous curve $y^2 = D_4(q)$ hits a rational base $q = \frac{17}{4}$ where $Q_{17/4,4}(W)$ splits into two quadratics---are natural arithmetic questions.

    \item \textbf{Exact Asymptotic Rate of the Discriminant Wall $\rho_k \to 1^+$.}
    Equation \eqref{eq:geom_mean_wall} proves that the geometric mean of the roots of $D_k(q) = 0$ approaches $1$ like $(2ek)^{1/(k-1)}$, while Table~\ref{tab:branch_walls} shows the outermost branch radius $\rho_k$ shrinking toward $1$ slightly more slowly, roughly at rate $(\ln k)/k$. Deriving the exact leading asymptotic formula for $\rho_k - 1$ as $k \to \infty$ from the Wronskian condition $U_{2k-2}(\cos\theta) + (2k-1) = 0$ remains open.

    \item \textbf{Re-Centering the Series to Bypass the $q = 2$ Wall for $k \le 6$.}
    Because the Lagrange--B\"urmann series \eqref{eq:lagrange_theta} is centered at $q = \infty$, its disk of convergence is blocked at $q = 2$ by $\rho_k > 2$ for degrees $k \le 6$. Expanding $\theta_{k,m}(q)$ around $q = 1$ (where $D_k(1) = (2k-1)^k > 0$ lies safely away from all branch points) in a M\"obius coordinate $\zeta = \frac{q-1}{q+c}$ could produce a convergent power series at $q = 2$ for every degree $k \ge 2$.
\end{enumerate}

\section{Conclusion}

Starting from the normalized zeta-derived curve family $u_{q,k}(\frac{1}{2}+ib)$, we derived the general degree-$2k$ plane curve equation $2q^k W^{k-1}x - Q_{q,k}(W) = 0$ and proved that the discriminant of its imaginary-axis crossing polynomial factors universally as $\operatorname{disc}_W(Q_{q,k}) = q^{\binom{k}{2}}D_k(q)$ with rigid boundary values at $q = 0$, $q = 1$, and $q = \infty$. On the computational side, unwrapping the curve's argument through the single Blaschke phase $\alpha_q(\theta)$ replaces an exponentially ill-conditioned polynomial problem with an optimal $O(k)$ scalar Newton solver ($O(1)$ per root) that stays accurate to $k = 10{,}000$, while Lagrange--B\"urmann inversion yields a Bernoulli-free closed-form binomial series whose exact domain of convergence $|q| > \rho_k$ is dictated by the complex roots of $D_k(q) = 0$ and unlocks base $q = 2$ precisely at $k = 7$. Finally, linking $\alpha_q'(\theta)$ directly to the Poisson-kernel speed $\Phi_q'(\theta)$ of the added Blaschke circle unites the geometric construction of the curve tower with the convergence analysis of its root solvers and opens concrete problems in Galois theory, elliptic curve arithmetic, and discriminant asymptotics.

\end{document}